\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}

\usepackage[sc]{mathpazo}
\usepackage[scaled=.90]{helvet}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,textwidth=6.26in,textheight=8.86in,
  top=1.07in,headheight=15pt,headsep=21pt,footskip=29pt]{geometry}
\usepackage{microtype,mathtools}
\usepackage{xcolor,tikz,caption,fancyhdr,titlesec,needspace}
\definecolor{accent}{HTML}{125461}
\definecolor{muted}{HTML}{46545C}
\definecolor{guide}{HTML}{838C91}
\definecolor{rust}{HTML}{99441D}
\usepackage[breaklinks,colorlinks,allcolors=accent,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Density of real chromatic roots of four-connected planar triangulations},
 pdfsubject={Proposed proof of density in (3,4) at prescribed order and treewidth four},
 pdfkeywords={chromatic polynomial, planar triangulation, real zeros, treewidth, golden identity}}
\usepackage{bookmark}
\fancypagestyle{first}{\fancyhf{}
  \fancyfoot[C]{\small\thepage}}
\titleformat{\section}{\large\bfseries\color{accent}}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .5ex minus .2ex}{1ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .5ex minus .2ex}{.65ex}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{example}{Example}
\newcommand{\calG}{\mathcal G}
\newcommand{\rot}{\mathcal R}
\newcommand{\gold}{q_\star}
\newcommand{\phig}{\varphi}
\newcommand{\wt}{\omega}
\newcommand{\triD}{\mathbf d}
\newcommand{\cl}[1]{\operatorname{cl}(#1)}
\newcommand{\co}{\mathbin{\odot}}
\newcommand{\eps}{\varepsilon}
\title{Density of real chromatic roots\\[3pt]
of four-connected planar triangulations}
\author{Vyacheslav Krushkal}
\date{December 2026}

\makeatletter
\hypersetup{pdfauthor={\@author}}
\renewcommand{\maketitle}{%
  \thispagestyle{first}%
  \begin{center}
    {\LARGE\bfseries\@title\par}
    \vspace{5pt}
    {\large\@author\par}
    \vspace{2pt}
    {\sffamily\small\color{muted}\@date\par}
  \end{center}}
\makeatother
\renewenvironment{abstract}{\par\small\noindent\textbf{Abstract.}\enspace}{\par}
\begin{document}
\maketitle
\begingroup
\small
\begin{abstract}
We propose a proof that the simple real chromatic roots of four-connected planar
triangulations of treewidth four are dense in $(3,4)$. More precisely,
for every compact $K\subset(3,4)$ and every sufficiently large $n$, these
roots, taken over graphs on exactly $n$ vertices, come within $C_K/n$ of
every point of $K$. The estimate holds across the golden point
$(5+\sqrt5)/2$, where the chromatic polynomial of every loopless planar
graph is positive. At every other point of $(3,4)$, both signs occur at
every sufficiently large order in the same class. The proof uses a three-dimensional
transfer calculation for triangulated disks and varies the lengths of
two chains subject to a fixed total order.
\end{abstract}
\vspace{5pt}
\noindent\textbf{Provenance.}
Vyacheslav Krushkal directed the project and supplied the prompts.
ChatGPT (Astra~6.3) carried out the research and drafted the paper.
This revision incorporates comments made by Fable~5.2 after the main
results were proved, including the $10^{14}$-vertex example in Section~\ref{sec:examples}.\par
\endgroup

\section{Introduction}
Let $P_G(q)$ be the chromatic polynomial of a finite loopless graph $G$.
For a nonnegative integer $q$ it counts proper colorings of $G$ with
$q$ available colors. Among the real numbers between three and four,
one point plays a special role. It is the Beraha number
\[
 \gold=B_{10}=2+\phig=\frac{5+\sqrt5}{2}=4\cos^2(\pi/10),
 \qquad \phig=\frac{1+\sqrt5}{2}.
\]
For a sphere triangulation $G$, Tutte's golden identity
\cite{Tutte,TutteNY} expresses $P_G(\gold)$ as a positive multiple of
$P_G(\phig+1)^2$. Fendley and Krushkal \cite[Sections~3--4]{FK}
explain this square by level--rank duality. Tutte's positivity theorem
$P_G(\gold)>0$ for triangulations extends to every loopless planar
graph \cite[Theorem~3.2]{PT}. How closely can a real root of a
triangulation approach a prescribed point of $(3,4)$ if we fix the
order in advance?

Write $\calG_n$ for the simple four-connected triangulations of the sphere
on $n$ vertices with treewidth exactly four. A simple root means a real
number $r$ with $P_G(r)=0$ and $P'_G(r)\ne0$.

\begin{theorem}[Approximation at prescribed order]\label{thm:main}
For every compact set $K\subset(3,4)$ there are constants $C>0$ and $N$
such that, for every integer $n\ge N$ and every $q\in K$, there exist
$G\in\calG_n$ and a simple root $r\in(3,4)$ of $P_G$ with
\[
                         |r-q|\le \frac{C}{n}.
\]
\end{theorem}

In particular these roots are dense in $(3,4)$. The graph may depend
on both $n$ and the target. Every open interval $J\subset(3,4)$ contains
at least $c_J n$ distinct simple roots across $\calG_n$ for all large
$n$, with $c_J>0$. Indeed, take targets spaced $3C/n$ apart in a
nondegenerate closed subinterval of $J$.

\begin{theorem}[Signs]\label{thm:signs}
For each $q\in(3,4)\setminus\{\gold\}$ and every sufficiently large $n$
there exist $G_-,G_+\in\calG_n$ with
$P_{G_-}(q)<0<P_{G_+}(q)$.
\end{theorem}

Section~\ref{sec:build} proves density and Theorem~\ref{thm:signs}.
Section~\ref{sec:gold} completes the proof of Theorem~\ref{thm:main}
and gives simple roots approaching $\gold$ from both sides at distance $O(1/n)$.

\Needspace{9\baselineskip}
\subsection*{Background and consequences}
Thomassen \cite{Thomassen} proved density for planar graphs in $(32/27,3)$ and
conjectured it in $(3,4)$. His Theorem~3.4 gives density in $(3,4)$ for
graphs of treewidth at most four without requiring planarity.
Royle's triangulations $X_{H,W_4}(n)$ have real roots tending to four
from below \cite[Theorem~5.2]{Royle}.

Perrett and Thomassen \cite[Theorem~1.2]{PT} proved density for planar graphs in
$(3,t_1)\cup(t_2,4)$ with $t_1\approx3.6180323$ and $t_2\approx3.6183569$.
Their operations need not preserve triangulations.
Perrett \cite[pp.~99--100]{Perrett} reports Royle's extension up to
$\gold$ from below. Royle \cite[slides~38--44]{RoyleTalk} later described
joint work with Melissa Lee on this question. See also \cite[Section~6,
footnote~2]{BHR}. The corollary settles Conjecture~1.1 and the part below
four of Conjecture~3.3 in \cite{PT}.

\begin{corollary}\label{cor:PT}
The real chromatic roots of loopless planar graphs are dense in $(32/27,4)$.
The only real $q<4$ for which $P_G(q)>0$ for every loopless planar graph
$G$ is $\gold$.
\end{corollary}

\begin{proof}
Combine \cite{Thomassen} below three with Theorem~\ref{thm:main}.
For the sign assertion, use Theorem~\ref{thm:signs} above three.
For $q\le3$ one of $K_1,K_2,K_3,K_4$ has nonpositive evaluation.

For a simple sphere triangulation $G$ of order $n$, Tutte's identity gives
\[
 P_G(\gold)=(\phig+2)\phig^{3n-10} P_G(\phig+1)^2 .
\]
If $P_G(\phig+1)=0$, conjugation gives $P_G(2-\phig)=0$ with $0<2-\phig<1$. For a loopless graph $G$ on $n$ vertices
with $c$ components, $(-1)^{n-c}P_G(x)>0$ on $(0,1)$. This follows by
deletion--contraction on a cycle edge, with forests as the base case
and parallel edges suppressed. To pass from triangulations to planar
graphs, use $P_G=P_{G+e}+P_{G/e}$ for a missing edge $e$ addable in the
plane, where $G/e$ identifies its endpoints. Induct on the order, then
on the number of missing edges, treating orders below three directly.
\end{proof}

\subsection*{Beraha numbers and the method}
Beraha's conjecture goes back to his 1975 thesis \cite{Beraha}.
Jackson's formulation \cite[Conjecture~18]{Jackson} asks for real roots of
plane triangulations arbitrarily close to each $B_\ell=4\cos^2(\pi/\ell)$,
$\ell\ge2$. Jacobsen and Salas \cite[Conjectures~1.1--1.3]{JS}
compare versions. Theorem~\ref{thm:main} covers $\ell\ge7$.

Beraha, Kahane and Weiss \cite{BKW,BKW78} gave a criterion for limits
of complex zeros of linear recurrences. Beraha and Kahane \cite{BK}
found complex chromatic roots tending to four. Beraha, Kahane and Weiss
\cite{BKW80} obtained real roots tending to $B_5$ and $B_7$
(see also \cite[footnote~6]{SS}). For triangular-lattice cylinders with free ends, Jacobsen, Salas and
Sokal \cite[Table~4]{JSS} found real roots numerically on both sides of $B_{10}$,
including $3.618033985241$ and $3.618033988777$ at width eleven.
Only $B_{10}$ among noninteger Beraha numbers is a chromatic
root~\cite{HR,SS}.

Shrock and Xu \cite[Section~VII]{SX} studied two-parameter families
of planar triangulations using the bases $-1,q-3,q-2$ of our fans.
Mactabi \cite[Theorem~1.1]{Mactabi} proposes a proof of accumulation
at every noninteger Beraha number for simple plane triangulations.
We use his calculus of four-vertex boundaries and his construction of
a dominant eigenvalue above $\gold$ \cite[Section~2, Proposition~2.2]{Mactabi}.
His Section~9.4 uses the same disk family at $\gold$. We include
the calculations we need.

Closing a chain of disks gives three terms. Varying two lengths at fixed
order balances two terms of opposite signs. Below $\gold$ a six-vertex
disk suffices. Above $\gold$ we turn a chain of rotated fans. The third
term is exponentially small at balance away from $\gold$. At $\gold$
a quadratic identity controls the derivative needed for the $1/n$ estimate.

\Needspace{10\baselineskip}
\section{Triangulated disks}
\label{sec:disk}
A disk has four distinct boundary vertices $(p,x,r,y)$ in cyclic order,
all four rim edges and triangular internal faces. The vertices $p,r$ are
its \emph{poles}, $x$ its input and $y$ its output. We use only simple
disks with nonadjacent poles. In the product $D_1\co D_2$ identify the
path $(p,y,r)$ of $D_1$ with $(p,x,r)$ of $D_2$, in that order, keeping
the rest disjoint.

Write $D^j$ for a product of $j$ copies of $D$.
Each new factor adds its weight to the order. Thus
\[
              \wt(D)=|V(D)|-3,\qquad
              \wt(D_1\co D_2)=\wt(D_1)+\wt(D_2).
\]
A quarter turn $\rot$ changes the ordered rim to $(x,r,y,p)$. We apply
it only when the rim has no diagonal. The disk $F$ consists of the rim
and the edge $xy$. Thus $F^j$ is a path of $j$ edges from $x$ to $y$
whose vertices are all adjacent to both poles. Set $Z=\rot(F^3)$.

All our disks are generated from $F$ by products and allowed turns.
When $xy$ is absent, the \emph{closure} $\cl D$ adds $xy$ in the external
face. Figure~\ref{fig:disks} illustrates the three operations.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.96cm,y=.96cm,line join=round,line cap=round,
 line width=.65pt, every node/.style={font=\small},
 pathline/.style={draw=accent,line width=1.35pt},
 seam/.style={draw=guide,line width=.85pt},
 vertex/.style={circle,inner sep=0pt,minimum size=3.65pt,fill=black}]
\begin{scope}[xshift=-5cm]
\coordinate (P) at (-1.55,0);\coordinate (R) at (1.55,0);
\foreach \i in {0,1,2,3}{
 \coordinate (t\i) at (0,{1.65-1.10*\i});
 \draw (P)--(t\i)--(R);}
\draw[pathline] (t0)--(t3);
\foreach \v in {P,R,t0,t1,t2,t3}\node[vertex] at (\v){};
\node[left] at (P) {$p$};\node[right] at (R) {$r$};
\node[above] at (t0) {$x$};\node[below] at (t3) {$y$};
\node at (0,-2.68) {$F^3$};
\end{scope}
\begin{scope}[xshift=-.52cm]
\coordinate (X) at (0,1.65);\coordinate (Y) at (0,-1.65);
\foreach \i in {0,1,2,3}{
 \coordinate (t\i) at ({-1.55+3.1*\i/3},0);
 \draw (X)--(t\i)--(Y);}
\draw[pathline] (t0)--(t3);
\foreach \v in {X,Y,t0,t1,t2,t3}\node[vertex] at (\v){};
\node[left] at (t0) {$p$};\node[right] at (t3) {$r$};
\node[above] at (X) {$x$};\node[below] at (Y) {$y$};
\node at (0,-2.68) {$Z=\rot(F^3)$};
\end{scope}
\begin{scope}[xshift=4.88cm]
\coordinate (P) at (-1.82,0);\coordinate (R) at (1.82,0);
\coordinate (X) at (0,1.8);\coordinate (Y) at (0,-1.8);
\coordinate (S) at (0,.64);\coordinate (T) at (0,-.52);
\draw (P)--(X)--(R)--(Y)--cycle;
\draw[seam] (P)--(S)--(R) (P)--(T)--(R);
\foreach \i/\j/\v/\w in {1/1/X/S,2/-1/S/T}{
 \coordinate (l\i) at (-.65,{.41+.44*\j});
 \coordinate (r\i) at (.65,{.41+.44*\j});
 \draw (\v)--(l\i)--(\w)--(r\i)--cycle;
 \draw[pathline] (P)--(l\i)--(r\i)--(R);}
\foreach \i in {1,2,3}{
 \coordinate (f\i) at (0,{-.52-.32*\i});
 \draw (P)--(f\i)--(R);}
\draw[pathline] (T)--(Y);
\draw[rust,line width=1pt,dashed] (X) .. controls (-3.34,1.8) and (-3.34,-1.8) .. (Y);
\foreach \v in {P,R,X,Y,S,T,l1,r1,l2,r2,f1,f2,f3}\node[vertex] at (\v){};
\node[left,inner sep=2pt] at (P) {$p$};\node[right] at (R) {$r$};
\node[above] at (X) {$x$};\node[below] at (Y) {$y$};
\node at (0,-2.68) {$\cl{Z^2\co F^4}$};
\end{scope}
\end{tikzpicture}
\caption{A fan, its quarter turn, and a 13-vertex triangulation. Thick
paths show the fan axes. The dashed edge $xy$ closes the last disk
through the outer face.}
\label{fig:disks}
\end{figure}

\Needspace{8\baselineskip}

\begin{lemma}\label{lem:geometry}
If $D$ is a product of at least three generated disks, then
$\cl D\in\calG_{3+\wt(D)}$.
\end{lemma}
\begin{proof}
Each gluing path is induced, since its endpoints are nonadjacent.
Gluing therefore preserves simplicity. Every triangle in the product
lies in a factor, and no triangle lies in the gluing path. It follows
inductively that every triangle bounds an internal face. A product of
two or more factors has no rim diagonal, so any such product may be
turned. With three or more factors the first input and last output have
only the two poles as common neighbors. Closure creates exactly the two
new facial triangles.

The closure has at least six vertices. We use the standard criterion
that a simple sphere triangulation on at least five vertices is
four-connected if and only if every triangle is facial
\cite[p.~147]{BLSV}. Thus the closure is four-connected.

A tree decomposition covers the vertices and edges by bags indexed
by a tree, with the bags containing each vertex forming a connected
subtree. Treewidth is the minimum possible largest bag size minus one.
Keep a bag containing the rim, starting with one bag for $F$. At each
gluing join the two rim bags to a new bag containing the poles, the
middle vertex of the seam, and the new input and output. This bag has
size five and connects the occurrences of each shared vertex. Turns
require no change and the closing edge is covered. Conversely, after
removing redundant bags, a leaf bag contains a vertex with all its
neighbors in that bag. Minimum degree at least four therefore forces width at least four.
\end{proof}

\Needspace{12\baselineskip}
\subsection{Three transfer coordinates}
For integers $q\ge4$, let $f_{ij}$ count extensions to $D$ of a
fixed proper rim coloring. The first index records whether the pole
colors agree, the second whether the input and output colors agree.
We use the following representatives.
\[
 \begin{array}{c|cccc}
          & f_{00} & f_{10} & f_{01} & f_{11} \\ \hline
   (p,x,r,y)&0123&0102&0121&0101
 \end{array}
\]
Royle \cite[Lemma~6.1]{Royle} relates these counts by interchanging
colors. Following \cite[Lemma~2.1]{Mactabi}, apply inclusion--exclusion
over non-rim edges. Each chosen edge imposes equality of its endpoint
colors. Each component disjoint from the rim contributes $q$. One
meeting consecutive rim sites gives zero. Two components connecting
the two opposite pairs would cross. Thus the count is polynomial in
$q$ and a linear combination of $1$ and the two equality indicators.
In particular
\begin{equation}\label{eq:pin}
                       f_{11}=f_{10}+f_{01}-f_{00}.
\end{equation}

Put $a=q-2$, $b=a-1$ and $L=a^2+a-1$. Following
\cite[Section~2]{Mactabi}, define
\begin{equation}\label{eq:triple}
 \triD(D)=(u,v,z)=(f_{01}-f_{00},\,f_{01}+bf_{00},\,f_{11}+af_{10}).
\end{equation}
Fix the pole colors. The matrix of extension counts from input to
output color is $uI+f_{00}J$ of size $a$ for distinct pole colors and,
by \eqref{eq:pin}, $uI+f_{10}J$ of size $a+1$ for equal pole colors.
Here $J$ is the all-ones matrix. The eigenvalue on vectors of sum zero
is $u$ in both cases. The eigenvalues on constant vectors are $v$ and
$z$, respectively.

Summing over the common site in a serial product multiplies these
matrices. Thus the triples multiply coordinatewise, a rule that holds
for all $q$ by polynomial continuation. In particular
\[
             \triD(F^j)=\big((-1)^j,b^j,a^j\big).
\]
A turn interchanges $f_{10}$ and $f_{01}$ and fixes $f_{00},f_{11}$.
Its action $R_a$ is given by
\begin{equation}\label{eq:rot}
\begin{aligned}
 f_{00}&=(v-u)/a,\qquad f_{10}=(z-u)/(a+1),\qquad f_{01}=f_{00}+u,\\
 R_a(u,v,z)&=(f_{10}-f_{00},\ f_{10}+bf_{00},\ f_{10}-f_{00}+(a+1)f_{01}).
\end{aligned}
\end{equation}
Closure requires that $x,y$ have distinct colors. In the turned disk
they are the poles, with $q(q-1)$ choices of colors. The entries of its
transfer matrix sum to $a(f_{10}+bf_{00})$. Substitution gives
\begin{equation}\label{eq:close}
 \boxed{\displaystyle P_{\cl D}(q)=q\big(az+(a^2-1)v-Lu\big).}
\end{equation}
Again this is a polynomial identity.

\begin{example}
The triple of $Z$ is
\begin{equation}\label{eq:z}
       \triD(Z)=(2b,\ 1+2b+b^3,\ ab^2).
\end{equation}
At $q=7/2$ it becomes $(1,17/8,3/8)$. For the 13-vertex graph
$G=\cl{Z^2\co F^4}$ in Figure~\ref{fig:disks}, apply \eqref{eq:close}
to $(1,(17/8)^2/16,(3/8)^2(3/2)^4)$ to obtain
$P_G(7/2)=-38115/8192$. The same formula gives
$P_G(3.59634)<0<P_G(3.59635)$.
\end{example}

\Needspace{11\baselineskip}
\subsection{The quadratic identity at the golden point}
For $(u',v',z')=R_a(u,v,z)$, the formulas above give
\begin{equation}\label{eq:conic}
 (v'z'-u'^2)-(vz-u^2)=(a^2-a-1)f_{00}(f_{01}-f_{10}).
\end{equation}
Indeed, $vz-u^2=af_{00}(f_{01}-f_{00})+(a+1)f_{10}f_{01}+(a^2-1)f_{00}f_{10}$.
At $a=\phig$ the turn therefore preserves the quadratic form $vz-u^2$.
The relation $vz=u^2$ holds there for $F$ and is preserved by products.
Consequently every generated disk satisfies
\begin{equation}\label{eq:gold}
                         vz=u^2\qquad(a=\phig).
\end{equation}
We will also use \eqref{eq:conic} on triples of real numbers, for which
it is the same algebraic identity.

\section{Balancing two terms at fixed order}\label{sec:balance}
From now on $1<a<2$, so $0<b<1$. Consider a generated disk $D$ on an
interval where $u\ne0$ and $v,z>0$. Define
\begin{equation}\label{eq:rho}
 \rho_D=-\frac{\log(z/|u|)}{\log a},\qquad
 \sigma_D=\log(v/|u|)+\rho_D\log b
         =\log\frac{vz}{u^2}+\rho_D\log(ab).
\end{equation}
Both functions are additive under products. In $D^m\co F^k$ the
ratio of the last coordinate to the absolute first coordinate is
$a^{k-m\rho_D}$. When $k=m\rho_D$, the analogous ratio for the
middle coordinate is $\exp(m\sigma_D)$. We need $\rho_D>0$ so that
both lengths are positive, and $\sigma_D<0$ so that the middle term
is small. By \eqref{eq:gold} one always has $\sigma_D(\phig)=0$
when defined.

\begin{lemma}[Local approximation]\label{lem:balance}
Let $I\subset(1,2)$ be a nondegenerate compact interval on which $D$
has $u\ne0$, $v,z>0$, $\rho_D>0$ and $\rho'_D\ne0$. Suppose either
\begin{enumerate}
\item[\rm(i)] $\sigma_D<0$ on $I$, or
\item[\rm(ii)] $\phig$ is an endpoint of $I$ and
$\sigma_D(a)\le -c|a-\phig|$ on $I$ for some $c>0$.
\end{enumerate}
There are constants $C_I,N_I$ such that for every $n\ge N_I$ and
$a_0\in I$ a graph in $\calG_n$ has a simple root within $C_I/n$
of $2+a_0$. The root may be taken in $2+I$.
\end{lemma}

\begin{proof}
Write $\rho=\rho_D$, $\sigma=\sigma_D$, and $w=\wt(D)$. For odd $n$
put $\eps=0$, and for even $n$ put $\eps=1$. Take $m$ a positive even
integer and set
\begin{equation}\label{eq:order}
 k=n-3-3\eps-mw,\qquad
 G=\cl{D^m\co F^k\co Z^\eps}.
\end{equation}
A zeroth power denotes an omitted factor. Whenever $k>0$ it is even,
and $G\in\calG_n$ by Lemma~\ref{lem:geometry}. The factor $Z^\eps$
accommodates both parities of $n$ without changing the signs of the
three coordinates.

Write $(u_Z,v_Z,z_Z)=\triD(Z)$ and put $\Delta(a)=k-m\rho(a)$. Dividing \eqref{eq:close} by the positive
factor $qL|u|^m u_Z^\eps$ gives the exact expression
\begin{equation}\label{eq:balance}
 \alpha_\eps(a)\,a^{\Delta(a)}
       +\beta_\eps(a)\,b^{\Delta(a)}\exp(m\sigma(a))-1,
 \qquad
 \alpha_\eps=\frac aL\left(\frac{z_Z}{u_Z}\right)^\eps,\quad
 \beta_\eps=\frac{a^2-1}{L}\left(\frac{v_Z}{u_Z}\right)^\eps .
\end{equation}
The coefficients are smooth and positive on $I$.

\smallskip
\noindent\textit{A simple crossing.}
Choose $B_0>0$ so that, for both parities and throughout $I$,
\[
                \alpha_\eps a^{-B_0}<1/2,\qquad
                \alpha_\eps a^{B_0}>2 .
\]
Since $\Delta'=-m\rho'$, the logarithmic derivatives of the two
positive terms in \eqref{eq:balance} are, respectively,
\[
 \frac{\alpha_\eps'}{\alpha_\eps}+\frac{\Delta}{a}-m\rho'\log a,
 \qquad
 \frac{\beta_\eps'}{\beta_\eps}+\frac{\Delta}{b}
                          +m(\sigma'-\rho'\log b).
\]
On $|\Delta|\le B_0$ the first term is bounded away from zero.
Since $|\rho'|$ is also bounded away from zero, for all large $m$
the derivative of the first term has constant sign and magnitude
at least $c_1m$ for some $c_1>0$.
The second term and its derivative have magnitudes at most
$C_1\exp(m\sigma)$ and $C_1m\exp(m\sigma)$, respectively, on the
same set, since $b$ is bounded away from zero and $\sigma',\rho'$
are bounded.
Choose $\tau>0$ so large that $C_1 e^{-\tau}<\min(1/4,c_1/2)$.
If $\Delta$ traverses $[-B_0,B_0]$ with $m\sigma\le -\tau$, then
\eqref{eq:balance} changes sign and its derivative never vanishes
during the crossing. Its zero is simple, as is the corresponding
zero of $P_G$.

\smallskip
\noindent\textit{Choosing the lengths.}
At a target $x\in I$ choose $m$ to be a nearest even integer to
\[
                         \frac{n-3-3\eps}{w+\rho(x)} .
\]
Then $|\Delta(x)|\le w+\max_I\rho$. Uniformly in $x$, for all large $n$
both $m$ and $k$ are at least $c_2 n$ for some $c_2>0$, because
$\min_I\rho>0$. Also $|\Delta'|=m|\rho'|\ge c_3n$ on $I$.
Choose $A_0$ with $c_3 A_0>B_0+w+\max_I\rho$. If
$[x-A_0/n,x+A_0/n]\subset I$, the values of $\Delta$ there cover
$[-B_0,B_0]$.

\smallskip
\noindent\textit{Allowing an endpoint.}
Choose a constant $M>A_0$, with $c c_2(M-A_0)>\tau$ in case~{\rm(ii)}.
Move $a_0$ to the nearest point $x$ of the interval obtained by removing
a length $M/n$ at each end of $I$. This interval is nonempty for large
$n$. In case~{\rm(i)}, $m\sigma\le -\tau$ on $I$ for all large $n$.
In case~{\rm(ii)}, on $[x-A_0/n,x+A_0/n]$ one has
\[
 m\sigma(a)\le -c c_2 n\,|a-\phig|
             \le -c c_2(M-A_0)<-\tau .
\]
Thus the crossing gives a simple root at distance at most
$(M+A_0)/n$ from $2+a_0$ in either case.
\end{proof}

\begin{lemma}[Signs at a point]\label{lem:sign}
If at a fixed $a\in(1,2)$ a generated disk $D$ satisfies $u\ne0$,
$v,z>0$, $\rho_D>0$ and $\sigma_D<0$, then both signs occur at
$q=2+a$ in $\calG_n$ for every sufficiently large $n$.
\end{lemma}
\begin{proof}
Choose $\theta$ a little smaller than $\rho_D$ so that $\theta>0$
and $\sigma_D+(\theta-\rho_D)\log b<0$. In \eqref{eq:order} take $m$
to be a nearest even integer to $(n-3-3\eps)/(w+\theta)$, with
$w=\wt(D)$. Then $k/m\to\theta$. The positive terms in
\eqref{eq:balance} have exponential rates per copy of $D$ given by
\[
  (\theta-\rho_D)\log a,\qquad
  \sigma_D+(\theta-\rho_D)\log b,
\]
respectively. Both rates are negative, so the normalized expression
tends to $-1$. With $\theta>\rho_D$ instead, the first term tends to
infinity, giving the other sign.
\end{proof}

\Needspace{16\baselineskip}
\section{Construction on the two open intervals}\label{sec:build}

\subsection{A small disk for the lower interval}\label{sec:lower}
For $Z$ in \eqref{eq:z} we have
\[
 \frac{z_Z}{u_Z}=\frac{ab}{2},\qquad
 \frac{v_Zz_Z}{u_Z^2}=\frac{a(1+2b+b^3)}4 .
\]
On $(1,2)$ the ratio $ab/2$ increases from zero to one. Thus
$\rho_Z>0$ and $\rho'_Z<0$ there. The second ratio is strictly
increasing with positive derivative and equals one at $a=\phig$.
Since $ab<1$ for $1<a<\phig$, \eqref{eq:rho} gives
\begin{equation}\label{eq:left}
  \sigma_Z(a)<0\quad(1<a<\phig),\qquad
  \sigma_Z(\phig)=0,\qquad \sigma'_Z(\phig)>0.
\end{equation}
Hence $Z$ works on every compact subinterval of $(1,\phig]$, with
a linear bound at $\phig$.

If a disk $D$ has $\rho'_D=0$ at a specified point, replace it by
$D^\mu\co Z$. There $\rho'_{D^\mu\co Z}=\rho'_Z\ne0$. By additivity,
taking $\mu$ large preserves any strict signs of $\rho_D$, $\sigma_D$
and $\sigma'_D$ at that point.

\subsection{Rotated fans}
For $j\ge2$ write $T_j=\rot(F^j)$ and
$\triD(T_j)=(u_j,v_j,z_j)$. Thus $Z=T_3$. For odd $j\ge3$,
\eqref{eq:rot} gives
\begin{equation}\label{eq:fans}
 u_j=\frac{a^{j+1}-(a+1)b^j-1}{a(a+1)},\quad
 v_j-u_j=1+b^j,\quad z_j-u_j=\frac{a+1}{a}(b^j-b).
\end{equation}
For a differentiable version of \cite[Lemma~2.2b]{Mactabi}, put
\[
       \delta_j=\log(v_j/u_j),\qquad
       \lambda_j=-\frac{\log(z_j/u_j)}{\delta_j},
       \qquad \kappa(a)=a-\frac1a .
\]

\begin{lemma}\label{lem:fan}
For every odd $j\ge3$ and $1<a<2$ one has
$v_j>u_j>z_j>0$ and $\delta_j>0$. Moreover $\lambda_j(\phig)=1$.
As $j\to\infty$ through odd integers, $\delta_j\to0$ and
$\lambda_j\to\kappa$ uniformly with their first derivatives on compact
subintervals of $(1,2)$.
\end{lemma}
\begin{proof}
By \eqref{eq:fans}, $v_j>u_j>z_j=(a^j+1)/(a+1)+b^j-a$. Now
\[
 z_3=ab^2>0,\qquad z_{j+2}-z_j=b\big(a^j-(1-b^2)b^{j-1}\big)>0.
\]
This proves positivity, and \eqref{eq:gold} gives $\lambda_j(\phig)=1$.

On compact subintervals $b^j$ and $1/u_j$ tend to zero in $C^1$.
For the latter, factor $a^{j+1}$ from the numerator in
\eqref{eq:fans}. The remaining factor tends to one in $C^1$. Set
\[
     X_j=\frac{1+b^j}{u_j},\qquad
     Y_j=\frac{(a+1)(b-b^j)}{a u_j}.
\]
Then $\delta_j=\log(1+X_j)$ and
\[
  \lambda_j=\frac{(a+1)(b-b^j)}{a(1+b^j)}
        \frac{-\log(1-Y_j)}{Y_j}\frac{X_j}{\log(1+X_j)} .
\]
The last two quotients extend analytically with value one at zero,
so the limit with first derivatives is $(a+1)b/a=\kappa(a)$.
\end{proof}

\Needspace{13\baselineskip}
\subsection{A second turn}
Define
\[
 (U,V,W)(a,s,\lambda)=R_a(1,\exp s,\exp(-\lambda s)).
\]
For odd $j\ge3$ and positive integers $i,\ell$ consider the disk
\begin{equation}\label{eq:family}
            D_{j,i,\ell}=\rot(T_j^i)\co T_j^\ell .
\end{equation}
Each turn is allowed since $T_j$ has chordless rim. With
$s_j=i\delta_j$ and $h_j=\ell\delta_j$, the triple of $D_{j,i,\ell}$ divided by
$u_j^{i+\ell}$ is exactly
\begin{equation}\label{eq:normalized}
       (U,\ V\exp h_j,\ W\exp(-\lambda_j h_j)),
       \qquad (U,V,W)=(U,V,W)(a,s_j,\lambda_j).
\end{equation}
In particular one can prescribe $s,h>0$ at any \emph{fixed} $a$ by
taking $i,\ell$ to be nearest integers to $s/\delta_j(a),h/\delta_j(a)$.
As $j$ grows the normalized triples converge to
\begin{equation}\label{eq:limit}
        (U,\ V\exp h,\ W\exp(-\kappa h)),
        \qquad (U,V,W)=(U,V,W)(a,s,\kappa(a)).
\end{equation}
Consequently any strict inequalities between continuous functions of
these limiting coordinates persist for large finite $j$.

We record the behavior of the turned triple as $s\downarrow0$. By
\eqref{eq:rot}, when $\lambda=\kappa(a)$,
\begin{equation}\label{eq:expansion}
\begin{aligned}
 U&=\frac{e^{-\kappa s}-1}{a+1}-\frac{e^s-1}{a}
      =-s+O(s^2),\\
 V&=\frac{e^{-\kappa s}-1}{a+1}+\frac{b(e^s-1)}a
      =\frac{\kappa(\kappa+1)}{2(a+1)}s^2+O(s^3),\\
 W&=U+(a+1)\big(1+(e^s-1)/a\big)=a+1+O(s).
\end{aligned}
\end{equation}
The linear coefficient of $V$ vanishes identically because
$\kappa/(a+1)=b/a$. In particular $U/s$, $V/s^2$ and $W$ in these
formulas extend real analytically in $(a,s)$ to $s=0$ and have nonzero
values there.

\begin{proposition}\label{prop:upper}
At each $a\in(\phig,2)$ a finite disk satisfies $u\ne0$, $v,z>0$,
$\rho_D>0$, $\rho'_D\ne0$ and $\sigma_D<0$.
\end{proposition}
\begin{proof}
Following \cite[Proposition~2.2]{Mactabi}, use $\kappa>1$
and take $s>0$ small in \eqref{eq:limit}. Choose
\begin{equation}\label{eq:h}
             h=\frac{1+\log(W/|U|)}{\kappa}.
\end{equation}
The ratio of the third coordinate to the absolute first coordinate is
$e^{-1}$. By \eqref{eq:expansion} the logarithm of the corresponding
ratio for the second coordinate is
\[
      \log(V/|U|)+h=(1-1/\kappa)\log s+O(1)
                         \longrightarrow-\infty .
\]
Thus both ratios lie strictly between zero and one for a finite disk
from \eqref{eq:family}. This gives $\rho_D>0$ and $\sigma_D<0$.
Apply the derivative adjustment of Section~\ref{sec:lower} if needed.
\end{proof}

\begin{proof}[Proof of density and Theorem~\ref{thm:signs}]
By \eqref{eq:left}, Proposition~\ref{prop:upper} and continuity,
each $a\ne\phig$ in $(1,2)$ lies inside an interval satisfying
Lemma~\ref{lem:balance}\,\textup{(i)}. This gives density in both
open intervals, hence in $(3,4)$. Lemma~\ref{lem:sign} gives both signs.
\end{proof}

\Needspace{13\baselineskip}
\section{Crossing the golden point}\label{sec:gold}
Since $\sigma_D(\phig)=0$ whenever defined, we need a negative derivative
on the right.
The issue is to control the large exponents in \eqref{eq:family} when
differentiating.

\begin{proposition}\label{prop:derivative}
There is a finite generated disk $D$ for which at $a=\phig$ we have
\[
 u\ne0,\quad v,z>0,\quad \rho_D>0,\quad \rho'_D\ne0,\quad
             \sigma_D=0,\quad \sigma'_D<0.
\]
\end{proposition}
\begin{proof}
Near $(\phig,s,1)$ for small $s>0$ we have $U<0$ and $V,W>0$. Set
\[
 \Psi(a,s,\lambda)=\log\frac{V(a,s,\lambda)W(a,s,\lambda)}
                              {U(a,s,\lambda)^2},
 \qquad \Psi_0(a,s)=\Psi(a,s,\kappa(a)).
\]
At $a=\phig$ and $\lambda=1$ the input $(1,e^s,e^{-s})$ satisfies
\eqref{eq:gold}. By \eqref{eq:conic} so does its turn. Thus
\begin{equation}\label{eq:exact}
           \Psi(\phig,s,1)=0,\qquad \partial_s \Psi(\phig,s,1)=0 .
\end{equation}
Also $\partial_a \Psi_0(\phig,s)$ stays bounded as $s\downarrow0$.
Indeed, at $\lambda=\kappa(a)$ the argument of the logarithm equals
$(V/s^2)W/(U/s)^2$. By \eqref{eq:expansion} this quotient extends
analytically to $s=0$, with value $\kappa(\kappa+1)/2>0$ there.

Fix $s>0$ small. At $a=\phig$, \eqref{eq:h} gives
$h=1+\log(W/|U|)=-\log s+O(1)$.
For large odd $j$ choose $i_j,\ell_j$ by rounding
$s/\delta_j(\phig)$ and $h/\delta_j(\phig)$ to nearest integers.
These integers are now \emph{fixed} when $a$ varies. Let
$D_j=D_{j,i_j,\ell_j}$, $s_j(a)=i_j\delta_j(a)$ and
$h_j(a)=\ell_j\delta_j(a)$. At $\phig$ the signs in \eqref{eq:normalized}
are $(-,+,+)$ for large $j$. By \eqref{eq:limit} and \eqref{eq:h},
\begin{equation}\label{eq:rholimit}
 \frac{z_{D_j}}{|u_{D_j}|}\longrightarrow e^{-1},\qquad
            \rho_{D_j}(\phig)\longrightarrow 1/\log\phig .
\end{equation}

For $g_j=\log(v_{D_j}z_{D_j}/u_{D_j}^2)$, \eqref{eq:normalized} gives
\[
  g_j(a)=\Psi(a,s_j(a),\lambda_j(a))
                       +(1-\lambda_j(a))h_j(a).
\]
At $\phig$, $\partial_s\Psi=0$ and $\lambda_j=1$ by \eqref{eq:exact}
and Lemma~\ref{lem:fan}. Thus the coefficients of $s'_j$ and $h'_j$
vanish \emph{before} taking limits. Evaluating the partial derivatives
at $(\phig,s_j(\phig),1)$ gives
\begin{align*}
 g'_j(\phig)
     &=\partial_a \Psi+\lambda'_j(\phig)\,\partial_\lambda \Psi
                    -\lambda'_j(\phig) h_j(\phig)\\
     &\longrightarrow \partial_a \Psi_0(\phig,s)-\kappa'(\phig)h .
\end{align*}
The limit uses Lemma~\ref{lem:fan} and continuity for fixed $s$.
Since $\log(ab)=0$ at $\phig$, \eqref{eq:rho} and \eqref{eq:rholimit}
give
\begin{equation}\label{eq:limitderivative}
 \lim_{j\to\infty}\sigma'_{D_j}(\phig)
 =\partial_a \Psi_0(\phig,s)-\kappa'(\phig)h
       +\frac{1/\phig+1/(\phig-1)}{\log\phig}.
\end{equation}
The right side tends to $-\infty$ as $s\downarrow0$, since the first
term stays bounded, $\kappa'(\phig)=1+\phig^{-2}>0$ and $h\to\infty$.
Choose $s$ first to make the limit negative, then a finite $j$ large
enough to have $\sigma'_{D_j}(\phig)<0$ and $\rho_{D_j}(\phig)>0$.
Equation~\eqref{eq:gold} gives $\sigma_{D_j}(\phig)=0$.
If $\rho'_{D_j}(\phig)=0$, the disk $D_j^\mu\co Z$ works for
large $\mu$ by Section~\ref{sec:lower}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Use $Z$ on the left of $\phig$ and the disk of
Proposition~\ref{prop:derivative} on the right. The derivative signs there and in \eqref{eq:left} give
$\sigma_D(a)\le-c|a-\phig|$ by the mean value theorem on two short
compact intervals meeting at $\phig$. The other
hypotheses of Lemma~\ref{lem:balance}\,\textup{(ii)} persist by continuity.
We obtain the uniform estimate across $\phig$ and simple roots on both
sides within $C/n$ of $\gold$. Together with Section~\ref{sec:build}
this covers $K-2$ by neighborhoods. Take a finite subcover and the
largest constants and thresholds.
\end{proof}

\Needspace{12\baselineskip}
\subsection{Sizes and two examples in the Perrett--Thomassen gap}\label{sec:examples}
Figure~\ref{fig:disks} gives a 13-vertex example below $\gold$.
Above $\gold$ the construction can be very large. For instance, using
\eqref{eq:h} and rounding $i,\ell$ as in Section~\ref{sec:build}
gives the following disks. The last three columns are approximate,
with $r_v=v_D/|u_D|$ and $r_z=z_D/|u_D|$.
\[
\renewcommand{\arraystretch}{1.19}\begin{array}{c c r r c c}
a&s&j&|V(D)|& r_v & r_z\\ \hline
1.8&10^{-3}&37&2.64\cdot10^{11}&0.9973&0.3699\\
1.9&10^{-2}&59&2.76\cdot10^{18}&0.9779&0.3791\\
1.9&2\cdot10^{-5}&91&6.84\cdot10^{27}&0.9451&0.3686
\end{array}
\]
Both ratios are strictly between zero and one in each row, as required
in Proposition~\ref{prop:upper}. The sizes are sensitive to $s$.
No minimality is asserted.

\smallskip\noindent\textit{The local constant.}
At $a=\phig$, taking $s=0.01$ and $j=21$ in
Proposition~\ref{prop:derivative} gives
\[
 D=D_{21,93,61411}=\rot(T_{21}^{93})\co T_{21}^{61411},
 \qquad \wt(D)=1\,291\,584 .
\]
This disk has $1\,291\,587$ vertices. From \eqref{eq:rho} and
\eqref{eq:normalized}, with $i$ and $\ell$ fixed when differentiating,
\[
 2.067<\rho_D<2.068,\qquad -183<\rho'_D<-182,\qquad
                        -1.9<\sigma'_D<-1.8 .
\]
On a sufficiently short interval to the right of $\phig$, one may take
$C_I=2\cdot10^{10}$ in Lemma~\ref{lem:balance}. Indeed take $B_0=5$.
At $\phig$ the pairs $(\alpha_\eps,\beta_\eps)$ are
$(1/2,1/2)$ and $(1/4,1)$. On $|\Delta|\le5$ the leading terms of
the two logarithmic derivatives divided by $m$ are
$-\rho'\log a$ and $\sigma'-\rho'\log b$. At $\phig$ the first
exceeds $87$ and the second has absolute value below $91$. Since
$\alpha_\eps a^\Delta\ge\phig^{-5}/4$ and $\beta_\eps b^\Delta\le\phig^5$
there, continuity allows $c_1=1$, $C_1=2000$, $\tau=10$ and $c=1$.
Take $c_2=(1\,300\,000)^{-1}$, $c_3=180c_2$,
$A_0=9.5\cdot10^9$ and $M=10^{10}$. This is a local bound for
all sufficiently large orders.

\smallskip\noindent\textit{A prescribed order.}
For $n=10^{14}$ and $q=3.61821$, rounding as in Lemma~\ref{lem:balance} gives
\[
 G=\cl{D^m\co F^k\co Z},\qquad m=77\,424\,188,\qquad k=157\,566\,202.
\]
Then $6+m\wt(D)+k=10^{14}$. The terms $X=\alpha_1 a^k r_z^m$ and
$Y=\beta_1 b^k r_v^m$ in \eqref{eq:balance} satisfy
\[
\renewcommand{\arraystretch}{1.14}\begin{array}{c|rr}
 q &\lfloor\log X\rfloor&\lfloor\log Y\rfloor\\ \hline
3.61821 & -1001 & -25084\\
3.61822 & 66944 & -94493
\end{array}
\]
So $X+Y-1$ changes from negative to positive. On $[3.61821,3.61822]$,
$6<10^{-9}(\log X)'<7$ and $-8<10^{-9}(\log Y)'<-6$.
Since $X>2Y$ already on the left, $(X+Y)'>0$ throughout.
Hence $P_G$ has exactly one root in this interval and it is simple.

\smallskip\noindent\textit{A smaller witness.}
The graph $\widehat G=\cl{\rot(T_{16}^{25})\co T_9^{125}\co T_{11}^{12}}$
has $3+16\cdot25+9\cdot125+11\cdot12=1660$ vertices.
Let $u$ be the first coordinate before closure and put
$E=P_{\widehat G}/(qLu)$. Exact rational substitution in
\eqref{eq:rot}--\eqref{eq:close} gives
\[
 \renewcommand{\arraystretch}{1.16}\begin{array}{c|rrrr}
 q&3.61814&3.61815&3.61821&3.61822\\ \hline
 \lfloor10^9 E\rfloor&154&-146&-164&129
 \end{array}
\]
On $[3.61814,3.61815]$ we have $-0.05<E'<-0.01$, and on
$[3.61821,3.61822]$ we have $0.01<E'<0.05$. Also $u>0$ on both.
Thus $\widehat G$ has a simple root in each interval, both in $(\gold,t_2)$.

\Needspace{13\baselineskip}
\noindent\textit{Checking the bounds.}
For fans of either parity, put $\eta_j=(-1)^j$ and
$\theta_j=b^j-\eta_j$. Then \eqref{eq:rot} gives
\[
 u_j=\frac{a^j-\eta_j}{a+1}-\frac{\theta_j}{a},\qquad
 \frac{v_j}{u_j}=1+\frac{\theta_j}{u_j},\qquad
 \frac{z_j}{u_j}=1+\frac{(a+1)(\theta_j+a\eta_j)}{a u_j}.
\]
For $\widehat G$ turn $(1,(v_{16}/u_{16})^{25},(z_{16}/u_{16})^{25})$,
divide by its new first coordinate, and multiply by the remaining
normalized triples. Use interval differentiation on ten equal parts
of each bracket for $E'$ and on the full bracket for $(\log X)'$ and $(\log Y)'$.

The script \texttt{verify-examples.py} uses repeated squaring and
rounds interval endpoints outwards to multiples of $10^{-80}$. For $\log x$, extract powers of two and
use $2\sum_{r=0}^{159} t^{2r+1}/(2r+1)$ with $t=(x-1)/(x+1)$,
$|t|<1/2$. The tail is at most $2|t|^{321}/(321(1-t^2))$.
For $e^x$ with $|x|<1/10$ the Taylor polynomial of degree 80 has
error below $10^{-80}$. Independently, \texttt{check-1660.py} builds $\widehat G$ and checks
the four signs by tracking colorings of the vertices adjacent to the unprocessed part.
Neither script is needed for the theorems.

\section{Treewidth and the endpoint four}\label{sec:width}
For every $\eta>0$ we get simple roots in $(4-\eta,4)$ at every
sufficiently large order. Thus roots of $G_n\in\calG_n$ can tend to four
from below, with no rate asserted at four.

Royle's $X_{H,W_4}(n)$ is also four-connected. Its cylinder has
$n$ square rows and $n-1$ layers
\cite[Theorem~3.3 and Figures~2--4]{Royle}. The cap $H$ has two squares separated by an
octagon numbered cyclically modulo eight. The outer square vertices
join respectively to triples of consecutive octagon vertices centered
at $0,2,4,6$, and the inner ones to triples centered at $1,3,5,7$.
The inner square has one diagonal. In each annulus a square edge
has just one common neighbor on the octagon and an octagon edge has
just one on the square. Opposite inner corners have disjoint triples,
so the diagonal belongs only to the two innermost faces. Each annulus contributes $4+8=12$ triangles. The total of $26$
equals the number $2|V(H)|-6$ of internal faces.

In a cylinder layer each vertex joins two consecutive vertices of
the other square, and in the wheel $W_4$ every triangle uses the hub.
Thus all triangles are facial. Gluing along chordless squares creates
no further triangles, so the criterion in Lemma~\ref{lem:geometry} applies.

For $n\ge4$ the treewidth is at least five. Keep four consecutive rows.
Contract the first and last squares, giving two vertices of degree four
and eight of degree five.

A width-four decomposition would pass to the minor by deletion and
identification in each bag. By the leaf-bag argument of Lemma~\ref{lem:geometry} we could delete a vertex of degree at most four and complete
its neighbors to a clique in one bag. Only a new vertex can be chosen.
Each neighbor loses an edge and gains a diagonal, retaining degree five.
Repeating at the other new vertex leaves minimum degree five, a contradiction.

For a loopless graph of treewidth at most $t$, $P_G(t+x)$ has
nonnegative coefficients. Sokal \cite[remark after Lemma~6.5]{Sokal}
observed this consequence of Thomassen's proof
\cite[Theorems~3.3--3.4]{Thomassen}. Complete each bag
of a decomposition of width at most $t$ to a clique. Eliminate vertices
private to leaf bags. Each has at most $t$ later neighbors, all mutually
adjacent. Thus the completed graph's polynomial is a product of factors
$q-j$ with $0\le j\le t$. For a missing completion edge use
$P_G=P_{G+e}+P_{G/e}$. Its endpoints share a bag, so identifying
them preserves the width bound. Induct on order, then on missing
completion edges. Thus treewidth three excludes roots in $(3,4)$
and treewidth four excludes roots above four.

\end{document}